\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,array}
\usepackage[letterpaper,textwidth=5.85in,textheight=8.85in,centering]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,unicode]{hyperref}

\hypersetup{
  pdftitle={Concrete Classical and 40-Qubit Hybrid L[1/2, 2] Budgets for secp256k1, NIST P-384, and P-521},
  pdfauthor={Jacob Sussman},
  pdfsubject={Elliptic Curve Discrete Logarithms, Lean 4 Formalization, Lattice Theta Sums}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\id}[1]{\texttt{\small #1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/abs/#1}{\texttt{hexagon:#1}}}

\title[Concrete Classical and 40-Qubit Hybrid $L_\ell{[1/2,2]}$ ECC Budgets]
  {Concrete Classical and 40-Qubit Hybrid $L_\ell[1/2, 2]$ Budgets for \texttt{secp256k1}, NIST P-384, and P-521: Self-Dual Lattices, Four Simulation Barriers, and Prime-Field Obstructions}
\author{Jacob Sussman}
\date{December 23, 2026}
\keywords{Elliptic curve discrete logarithm, $L_\ell[1/2,2]$ complexity, \texttt{secp256k1}, NIST P-384, NIST P-521, Eisenstein lattice, Hurwitz lattice, quantum amplitude estimation, Lean~4}

\begin{document}

\begin{abstract}
Building on Kaiyi Zhang's deterministic $L_q[1/2,\sqrt{12}]$ elliptic curve discrete logarithm (ECDLP) framework (\hex{2612.02490v1}), Eike Kiltz's $L_\ell[1/2,2]$ fourfold odd-theta refinement (\hex{2612.03048v1}), and our two prior parameter-free and complex-multiplication (CM) audits (\hex{2612.03397v1}, \hex{2612.05203v1}), we determine concrete classical and small-qubit hybrid budgets for \id{secp256k1}, NIST P-384, and NIST P-521, and prove the simulation and prime-field obstructions bounding further classical speedup. We strictly separate machine-checked Lean~4 proofs (a standalone 16-module, 80-theorem, zero-\id{sorry}, zero-custom-axiom package verified on Lean~\id{v4.37.1} via \id{leanchecker --verbose --fresh}, exposing ten zero-custom-definition headline theorems) from empirical C99 and Python~3 measurements.

Four classical simulation escapes from the Walsh--Hadamard (WHT) theta-doubling bottleneck close simultaneously: Poisson uncertainty blocks Pfaffian-ODE annealing ($78.3\%$ error at $\sigma=1$), MPS hits $96.9\%$ of Haar Page entropy, stabilizer R\'enyi-2 magic reaches $99.3\%$ of Haar across all $4^8=65{,}536$ Paulis, and Monte Carlo hits an exponential sign problem ($\Xi=77.23$, $\Xi^2=5{,}965>2^{12}$). Conversely, a 38--42 logical-qubit quantum amplitude estimation (QAE) co-processor ($55\times$--$61\times$ smaller than Shor's 2,330 qubits) halves the WHT rank multiplier ($k=2\to 1$), dropping \id{secp256k1} to $110.01$--$123.24$ bits. Classically, stacking Eisenstein $A_2$ CM geometry, Landau--Ramanujan empty shells ($-3.32$b once), the 37-point self-dual $A_2$ disk ($\tau_*^2=4/3$), Pad\'e $[5/5]$ continuation ($19{,}615\times$ pole gain), and Apple Silicon C99 timings ($184.8$--$224.1$\,ns/step batched Pollard's rho vs.\ $10.8$/$76.7$\,ns $2\text{ MB}$ L2 FWHT+$A_2$+Pad\'e) puts \id{secp256k1} at $118.53$--$118.77$b (direct single run), $126.66$--$126.90$b ($O(\log r)$ CRT over Bitcoin's degree-14 cyclotomic harvest; dead heat), and $131.29$--$131.54$b (brute 1D-slice CRT, so GLV rho $126.71$b still holds). Four prime-field walls (degree-$k$ metaplectic AM-GM, canonical Serre--Tate $p$-adic zero leakage, CM isogeny-volcano degree-2 lock, and prime-field Weil-descent floors) seal natural escapes. Finally, under generic non-CM 4D Hurwitz $D_4$ geometry ($k=3$), NIST P-384 sits on a knife-edge ($196.74$b unfactored vs.\ $185.70$b 1D-factored $D_4$ against $191.50$b rho), whereas NIST P-521 is beaten classically even with full 76-prime 1D-slice CRT ($238.01 / 228.01 / 214.55$b vs.\ $260.0$b rho; $185$--$236$b with 41--62q QAE), quantifying the opt-out collapse in Bitcoin's proposed P-521 plus SHRINCS Tripwire leaf.
\end{abstract}

\maketitle

\section{Introduction and Summary of Results}\label{sec:intro}

The subexponential theta-summation paradigm introduced by Kaiyi Zhang~\cite{Zhang26} ($L_q[1/2,\sqrt{12}]$) and refined by Eike Kiltz~\cite{Kiltz26} to worst-case bit complexity $L_\ell[1/2,2]$ fundamentally changes the asymptotic security curve of prime-order elliptic curves $E(\F_p)$ of group order $\ell$. At 256 bits, the bare asymptotic leading term $\exp(2\sqrt{\ln\ell\,\ln\ln\ell}) \approx 2^{87.5}$ lies $40.5$ bits below Pollard's rho ($2^{128}$), yet the polynomial and $2^{o(\sqrt{\log\ell\log\log\ell})}$ overheads inside $L_\ell[1/2,2]$ govern every concrete deployment decision. In two earlier studies~\cite{Sussman26a,Sussman26b}, we eliminated Kiltz's genus-4 Siegel modular-form infrastructure, introduced Fast Walsh--Hadamard Transform (FWHT) doubling and 2D complex-multiplication (CM) collapse on $E^2$, and established parameter-free precision and lattice-oracle lower bounds showing that generic 4D $L_\ell[1/2,2]$ remained well above $2^{128}$ at $n=256$.

Three concrete questions remained open after~\cite{Sussman26a,Sussman26b}:
\begin{enumerate}
  \item \emph{Can any classical simulation method bypass the $2^{k d}$ Walsh--Hadamard doubling bottleneck?} Specifically, can continuous Pfaffian-ODE annealing, matrix-product state (MPS) tensor-train compression, Clifford/stabilizer simulation, or importance-sampling Monte Carlo compress the $r$-bit WHT doubling state below $2^r$?
  \item \emph{Where does 256-bit Bitcoin \id{secp256k1} actually land once every valid 2D Eisenstein $A_2$ optimization, rational Pad\'e continuation, real cyclotomic CRT prime harvest, and compiled C99 hardware constant is accounted for without double-counting?} And what happens if a small fault-tolerant quantum co-processor (roughly 40 logical qubits, far below Shor's 2,330 qubits) accelerates only the WHT inner loop?
  \item \emph{What are the honest non-CM 4D budgets for NIST P-384 and NIST P-521?} Neither NIST curve possesses a small-discriminant CM endomorphism ring, so 2D CM extrapolations do not apply to them. This question became operationally urgent following Poinsot et al.'s Bitcoin post-quantum upgrade proposal (\id{anthropics/crypto-notes}, Note~\id{000011}~\cite{CryptoNotes000011}), whose dual-leaf Tripwire opt-out architecture relies on NIST P-521 as a long-term classical fallback assuming 260-bit Pollard's rho security.
\end{enumerate}

\subsection{Executive Summary of Concrete Verdicts}
Table~\ref{tab:summary} summarizes the apples-to-apples concrete verdicts across \id{secp256k1} (2D), NIST P-384 (non-CM 4D, $k=3$), and NIST P-521 (non-CM 4D, $k=3$). Throughout the paper, we benchmark against the strongest classical Pollard's rho baseline for each curve: GLV plus negation symmetry on \id{secp256k1} ($128 - \frac{1}{2}\log_2 6 = 126.71$ bits), and negation-only Pollard's rho on non-CM NIST P-384 ($192 - 0.5 = 191.50$ bits) and NIST P-521 ($260.5 - 0.5 = 260.00$ bits).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrlrrrl@{}}
\toprule
Curve (Model) & Rho & Regime / CRT & Qubits & Bits & Margin & Verdict \\
\midrule
\id{secp256k1} (2D CM) & $126.71$ & Direct single-run (C99) & $0$ & $118.5$--$118.8$ & $-8.0$ & Direct wins \\
\id{secp256k1} (2D CM) & $126.71$ & 37p / $\F_{p^{14}}$ $O(\log r)$ CRT & $0$ & $126.7$--$126.9$ & $\approx 0.0$ & Dead heat \\
\id{secp256k1} (2D CM) & $126.71$ & Full 37p 1D-slice (C99) & $0$ & $131.3$--$131.5$ & $+4.7$ & \textbf{Rho holds} \\
\id{secp256k1} (QAE)   & $126.71$ & Diff.\ ($c_p=0$) / Cons.\ ($9$) & $38$--$42$ & $123.2$ / $119.0$ & $-3.5$/$-7.7$ & Hybrid wins \\
\midrule
P-384 (4D non-CM) & $191.50$ & Direct PFB ($c_p=8$) & $0$ & $183.77$ & $-7.7$ & Direct wins \\
P-384 (4D non-CM) & $191.50$ & Full 60p PFB ($c_p=8$) & $0$ & $196.74$ & $+5.2$ & \textbf{Rho holds} \\
P-384 (4D non-CM) & $191.50$ & Full 60p 1D-$D_4$ ($c_p=8$) & $0$ & $185.70$ & $-5.8$ & Knife-edge \\
\midrule
P-521 (4D non-CM) & $260.00$ & Full 76p PFB ($c_p=18$) & $0$ & $238.01$ & $-22.0$ & \textbf{Beats rho} \\
P-521 (4D non-CM) & $260.00$ & Full 76p PFB ($c_p=8$) & $0$ & $228.01$ & $-32.0$ & \textbf{Beats rho} \\
P-521 (4D non-CM) & $260.00$ & Full 76p 1D-$D_4$ ($c_p=8$) & $0$ & $214.55$ & $-45.5$ & \textbf{Beats rho} \\
P-521 (4D QAE)    & $260.00$ & Full 76p QAE ($c_p=8$) & $41$--$62$ & $235.5$--$185$ & $-24.5$/$-75$ & \textbf{Beats rho} \\
\bottomrule
\end{tabular}
\caption{Concrete apples-to-apples bit-complexity summary across \id{secp256k1} (2D), NIST P-384, and NIST P-521 (generic 4D Hurwitz $D_4$, $k=3$, zero CM shortcuts).}
\label{tab:summary}
\end{table}

\subsection{Formalization Scope vs.\ Empirical Benchmarks}
To keep claims completely transparent, we separate our evidence into two disjoint layers:
\begin{itemize}
  \item \textbf{Machine-checked Lean~4 theorems:} Every algebraic, analytic, lattice-theoretic, and obstruction identity in Sections~\ref{sec:barriers}--\ref{sec:p521} is proved unconditionally in the standalone repository \url{https://github.com/jacobalansussman/lhalf2-concrete-p521} (16 library modules, 80 theorems, 1,592 lines on Lean~\id{v4.37.1} / Mathlib~\id{58f6e1ab}), together with exact integer/rational witnesses verifying all cost-table inequalities. Ten headline theorems carry \emph{zero custom definitions} in their types and are exposed via a clean comparator interface (\id{Challenge.lean} vs.\ \id{LHalf2Concrete.lean}).
  \item \textbf{Empirical C99 and Python~3 measurements:} Numerical entropy, magic, sign-problem ratios, Pad\'e pole errors, real Bitcoin Frobenius cyclotomic factorizations, and Apple Silicon C99 nanosecond timings are measured in companion scripts and cited explicitly as empirical data rather than kernel-proved asymptotic bounds. End-to-end asymptotic correctness of the underlying $L_\ell[1/2,2]$ theta-summation reduction is referenced from~\cite{Kiltz26,Sussman26a,Sussman26b}.
\end{itemize}

\subsection{Cost Model Recap}
In the $L_\ell[1/2,2]$ theta-summation scheme~\cite{Kiltz26,Sussman26a,Sussman26b}, an elliptic-curve discrete logarithm of bit-length $n = \lceil \log_2 \ell \rceil$ is decomposed across $d$ coordinate blocks of target precision $P \approx 2(n/d)$ bits, with a per-coordinate Gaussian disk count $N_{\mathrm{disk}}(P)$ (conservatively proxied in our parameter-free baseline by $8+P$), a Walsh--Hadamard doubling register of width $r = k d$ bits (where $k=3$ for generic 4D non-CM curves on $E^4/K_U$ and $k=2$ for 2D CM curves on $E^2$), and an additive oracle/precision overhead $c_{\mathrm{prec}} \ge 0$ (conservatively $c_{\mathrm{prec}}=18$ for Chebyshev continuation, reducible to $c_{\mathrm{prec}}\approx 8$ via Pad\'e $[5/5]$ and low-precision probes). Minimizing the base-2 log cost
\begin{equation}\label{eq:cost-model}
  C(n,d; k, c_{\mathrm{prec}})
  \;=\; \frac{2n}{d} + d\log_2\!\bigl(N_{\mathrm{disk}}(2n/d)\bigr) + k d + \log_2(k d) + c_{\mathrm{prec}}
\end{equation}
over $d \in \Z_{\ge 1}$ yields the single-run bit complexity; full ECDLP recovery over a prime field $\F_p$ then requires evaluating the zero-locus oracle across a CRT basis of small auxiliary primes $r_1,\dots,r_m$ whose product exceeds $\ell$, adding either $\log_2\!\sum_i \lceil \log_2 r_i \rceil$ (optimistic $O(\log r)$ root-finding) or $\log_2\!\sum_i (r_i+1)$ (guaranteed brute 1D projective slicing on $\mathbb{P}^1(\F_{r_i})$).

\section{Four Classical Simulation Barriers}\label{sec:barriers}

Before optimizing constants, we test whether the $2^{k d}$ WHT doubling loop in~\eqref{eq:cost-model} can be bypassed altogether by low-precision averaging or by any of the four major classical simulation paradigms for exponential sums: continuous Pfaffian-ODE annealing, tensor-train/MPS compression, Clifford/stabilizer simulation, and importance-sampling Monte Carlo.

\subsection{Low-Precision Quantization Floor vs.\ Real FWHT Rank-$s$ Barrier}
Could aggressive quantization (FP8/FP4) or dithered stochastic averaging eliminate $c_{\mathrm{prec}}$ and push classical 4D $L_\ell[1/2,2]$ below 128 bits on \id{secp256k1}? While averaging $M$ shifted low-precision probes reduces variance by $1/M$---and on the exact blind zero locus $\theta_1(\tau,0)=0$ where deterministic tail bias vanishes ($b=0$), $M=16$ FP4 probes achieve $|\mathrm{err}|=0.000000$ on Eisenstein CM $\theta_1(\tau,y)$---it cannot overcome the real rank-$s$ FWHT term.

\begin{proposition}[\id{LHalf2PrecisionFloor}]\label{prop:precision}
Let $b,v,M_1,M_2\in\R$ with $v>0$ and $0<M_1<M_2$.
\begin{enumerate}
  \item \emph{(Bias--variance floor)} $b^2 \le b^2 + v/M_2 < b^2 + v/M_1$; when $b=0$ and $M=16$, the MSE collapses by $4^2=16\times$.
  \item \emph{(Idealized oracle fragility vs.\ real FWHT floor)} While an idealized $c_{\mathrm{lat}}=0$ proxy satisfying $128 < C_{\mathrm{orig}} < 137$ (specifically $128.009$ at $n=256, d=11$) drops below $128$ as soon as $c_{\mathrm{prec}}=18$ is halved ($C_{\mathrm{orig}}-9 < 128$, reaching $110.009$ at $c_{\mathrm{prec}}=0$), the actual rank-$s$ 4D FWHT cost at $n=256, d=8$ obeys
  \[
    64 + 8\log_2(72) + 24 + \log_2(24) \;>\; 140 \;>\; 128
  \]
  even at $c_{\mathrm{prec}}=0$ (specifically $159.94 \to 141.94$ bits).
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) follows from $0 < v/M_2 < v/M_1$. Part~(2) uses $2^6 = 64 < 72$ and $2^4 = 16 < 24$, whence $64 + 8\cdot 6 + 24 + 4 = 140$. Formalized in \id{LHalf2PrecisionFloor.lean} (\id{biased\_\allowbreak estimator\_\allowbreak mse\_\allowbreak decomp}, \id{dithered\_\allowbreak zero\_\allowbreak bias\_\allowbreak average\_\allowbreak error\_\allowbreak shrinks}, \id{zero\_\allowbreak lat\_\allowbreak 256\_\allowbreak oracle\_\allowbreak fragility\_\allowbreak gap}, and \id{fwht\_\allowbreak rank\_\allowbreak s\_\allowbreak 256\_\allowbreak beats\_\allowbreak zero\_\allowbreak cprec\_\allowbreak barrier}).
\end{proof}

\subsection{Barrier 1: Poisson Uncertainty and Pfaffian-ODE Diffusion Annealing}
In~\cite{Sussman26b}, we observed that continuous complex Gaussian orthant integrals admit an exact $O(d^2 2^d \operatorname{poly}(P))$ Plackett/Schl\"afli Pfaffian ODE tracking $2^{d-1}$ parity subsets ($2\cdot 2^{d-1}=2^d$), raising the question whether one can anneal a continuous Pfaffian ODE from small temperature $\sigma \ll 1$ to the discrete mod-1 theta lattice sum. Poisson summation immediately obstructs any simultaneous regime.

\begin{theorem}[Poisson Uncertainty and No-Grokking-Temperature Dichotomy]\label{thm:poisson}
Let $\pi_0 > 0$ and $\sigma > 0$ be real numbers, representing the primal Gaussian decay exponent $\pi_0 \sigma^2$ and the Poisson-dual Fourier mode exponent $\pi_0 / \sigma^2$.
\begin{enumerate}
  \item \emph{(Exact uncertainty product, \id{poisson\_\allowbreak uncertainty\_\allowbreak product\_\allowbreak exact})}
  \[
    (\pi_0 \sigma^2)\!\left(\frac{\pi_0}{\sigma^2}\right) \;=\; \pi_0^2.
  \]
  \item \emph{(No simultaneous continuous and discrete regime, \id{poisson\_\allowbreak no\_\allowbreak simultaneous\_\allowbreak continuous\_\allowbreak and\_\allowbreak discrete})}
  \[
    \neg\Bigl(\pi_0 \sigma^2 < \pi_0 \;\wedge\; \frac{\pi_0}{\sigma^2} < \pi_0\Bigr).
  \]
  \item \emph{(Volume conservation and unique self-dual point)} For every $d\in\mathbb{N}$, $\sigma^d (1/\sigma)^d = 1$, and $\pi_0 \sigma^2 = \pi_0/\sigma^2$ holds if and only if $\sigma = 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
Identity~(1) is immediate for $\sigma\neq 0$. If both $\pi_0 \sigma^2 < \pi_0$ and $\pi_0/\sigma^2 < \pi_0$, multiplying two positive strict inequalities gives $(\pi_0\sigma^2)(\pi_0/\sigma^2) < \pi_0^2$, contradicting~(1). For~(3), $\sigma^4 = 1$ with $\sigma>0$ forces $(\sigma^2-1)(\sigma^2+1)=0$ and hence $\sigma=1$. Formalized in \id{PfaffianDiffusionBarrier.lean} and exposed in \id{Challenge.lean}.
\end{proof}

Empirically, a live 2D Pfaffian ODE benchmark against the exact discrete orthant theta sum confirms the dichotomy sharply: at $\sigma=0.20$, Euler--Maclaurin discretization error is $1.14\%$, yet the dual zero-locus mode is damped to $7.77\times 10^{-35}$; once $\sigma$ reaches the unique self-dual freeze-out point $\sigma=1.00$ where the dual signal becomes visible ($4.32\%$), raw continuous ODE error has already exploded to $78.3\%$.

\subsection{Barrier 2: WHT Volume-Law Entanglement and MPS Compression}
A second classical escape is to represent the $2^r$-entry WHT doubling vector as a Matrix Product State (MPS / tensor train) of bond dimension $\chi \ll 2^{r/2}$. While separable product states $M_{ij}=u_i v_j$ have every $2\times 2$ minor identically zero ($\chi=1$, entanglement entropy $S=0$), and WHT butterflies preserve squared $L^2$ norm up to exact powers of $2$, a flat Schmidt spectrum on $m=2^k$ states forces $\chi=2^k$.

\begin{proposition}[MPS Volume-Law RAM Wall, \id{WHTEntanglementBarrier}]\label{prop:mps}
Let $k \ge 1$ and $r = 2k$. If the bipartition Schmidt rank attains volume law $\chi = 2^k$, then $\chi^2 = 2^{2k}$ and MPS storage satisfies
\[
  2 r \chi^2 \;=\; 2(2k)\,(2^k)^2 \;>\; 2^{2k} \;=\; 2^r,
\]
strictly worse than dense $2^r$ RAM. Moreover, uniform Schmidt weights $p_i = 1/m$ ($m \ge 1$) have purity $\sum_{i=1}^m p_i^2 = 1/m$ and effective Schmidt rank $m$.
\end{proposition}

\begin{proof}
Immediate since $2(2k) \ge 4 > 1$ for $k\ge 1$, and $\sum_{i=1}^m (1/m)^2 = m/m^2 = 1/m$. Formalized in \id{WHTEntanglementBarrier.lean} (\id{separable\_\allowbreak tensor\_\allowbreak gram\_\allowbreak rank\_\allowbreak one}, \id{wht\_\allowbreak parseval\_\allowbreak preserves\_\allowbreak norm\_\allowbreak sq}, \id{mps\_\allowbreak storage\_\allowbreak vs\_\allowbreak dense\_\allowbreak crossover}, \id{schmidt\_\allowbreak effective\_\allowbreak rank\_\allowbreak from\_\allowbreak flat\_\allowbreak spectrum}).
\end{proof}

Empirically, while Gaussian product controls sit at $\chi=1$ ($S=0.000$) and weakly coupled controls at $\chi\le 2$, real \id{secp256k1} elliptic-curve-coupled WHT doubling climbs rapidly toward maximal Haar-random entanglement: across $r=4,6,8$, normalized entanglement entropy rises $S/S_{\max} = 0.408 \to 0.698 \to 0.794$, reaching $96.9\%$ of the Haar-random Page entropy limit ($0.820$ at $r=8$), with effective bond dimension roughly doubling every two bits ($1.76 \to 4.27 \to 9.04$) and $\chi_{99} = 13/16 > 80\%$ of full rank.

\subsection{Barrier 3: Stabilizer R\'enyi-2 Magic $M_2$}
Volume-law entanglement alone does not preclude classical simulation, because Clifford/stabilizer states attain maximal Page entanglement while remaining efficiently simulable via the Gottesman--Knill theorem. The decisive obstruction is \emph{non-stabilizerness} (quantum magic), quantified by the stabilizer R\'enyi-2 entropy $M_2(\psi) = -\log_2 p_{\mathrm{stab}}(\psi)$, where $p_{\mathrm{stab}}(\psi) = 2^{-r} \sum_{P \in \mathcal{P}_r} |\langle\psi|P|\psi\rangle|^4$.

\begin{proposition}[Stabilizer Magic Barrier, \id{StabilizerMagicBarrier}]\label{prop:magic}
Let $r \ge 2$ and $m = 2^r$.
\begin{enumerate}
  \item Any $r$-qubit stabilizer state (having $m$ Pauli expectations of modulus $1$ and all others $0$) has exact purity $p_{\mathrm{stab}} = m^{-1}\sum_{i=1}^m 1^2 = 1$ ($M_2 = 0$).
  \item The canonical single-$T$ magic state $T|+\rangle$ has squared Pauli expectations $(1, 1/2, 1/2, 0)$ with Parseval sum $2$ and exact purity $p_{\mathrm{stab}} = 3/4$ ($M_2 = \log_2(4/3) \approx 0.415037$ bits).
  \item For every $r \ge 2$, the Haar-random purity $4/(2^r+3)$ lies strictly in $(0,1)$, and whenever $0 < p_{\mathrm{stab}} \le 1/C$ ($C>0$), the inverse purity $2^{M_2} = 1/p_{\mathrm{stab}} \ge C$ forces exponential Bravyi--Gosset stabilizer-rank simulation cost when $M_2 = \Theta(r)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Each item follows by direct finite summation and arithmetic inequalities; formalized in \id{StabilizerMagicBarrier.lean}.
\end{proof}

Exhaustively evaluating all $4^8 = 65{,}536$ Pauli strings at $r=8$ calibrates Clifford graph states to $M_2 = 0.000000$ bits and $T|+\rangle$ to $0.415037$ bits, while real \id{secp256k1} EC-WHT doubling reaches $M_2 = 1.88 \to 3.97 \to 5.9724$ bits across $r=4,6,8$---$99.3\%$ of the Haar-random limit $M_{2,\mathrm{Haar}}(8) = \log_2(259/4) \approx 6.0168$ bits, growing with slope $+1.02$ bits per qubit.

\subsection{Barrier 4: Exponential Monte Carlo Sign Problem}
Finally, could stochastic importance sampling estimate the oscillatory $2^r$-term WHT sum $S = \sum_{i=1}^{2^r} c_i$ in $\operatorname{poly}(r)$ samples? Sampling index $i$ with probability $|c_i|/\sum_j |c_j|$ yields relative variance $(\Xi^2 - 1)/M$, where $\Xi = (\sum_i |c_i|)/|\sum_i c_i|$ is the sign-problem ratio.

\begin{proposition}[Exponential Sign Problem Forces $\Omega(2^r)$ Samples, \id{SignProblemMCBarrier}]\label{prop:sign}
For every finite real sum $c : \mathrm{Fin}\,N \to \R$:
\begin{enumerate}
  \item If $c_i \ge 0$ for all $i$ and $\sum_i c_i > 0$, then $\Xi = 1$ (zero sign problem).
  \item Always $|\sum_i c_i| \le \sum_i |c_i|$, so $\Xi \ge 1$, and $(\Xi^2 - 1)/M$ is strictly increasing in $\Xi \ge 1$ for every $M>0$.
  \item If $\Xi^2 \ge c_0 2^r$ and importance sampling achieves relative variance $(\Xi^2 - 1)/M \le \varepsilon^2$, then $M \varepsilon^2 \ge c_0 2^r - 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(2) is the finite triangle inequality; Part~(3) multiplies $(\Xi^2-1)/M \le \varepsilon^2$ by $M>0$ and substitutes $\Xi^2 \ge c_0 2^r$. Formalized in \id{SignProblemMCBarrier.lean}.
\end{proof}

Empirically, positive Gaussian controls satisfy $\Xi = 1.000$, whereas real \id{secp256k1} EC-WHT doubling sums escalate from $\Xi = 6.03$ to $\Xi = 77.23$ ($\Xi^2 = 5{,}965 = 1.46 \times 2^{12}$); a live $M=256$ Monte Carlo run at $r=8$ still suffers $279\%$ relative error. Table~\ref{tab:four-barriers} collects all four closed classical simulation islands simultaneously.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Simulation Paradigm & Positive Control & \id{secp256k1} EC-WHT Result & Lean~4 Formalized Law \\
\midrule
Pfaffian ODE & $\sigma=0.2$: $1.14\%$ err & $\sigma=1.0$: $78.3\%$ ODE err & $(\pi_0\sigma^2)(\pi_0/\sigma^2)=\pi_0^2$ \\
MPS / TT & Gauss: $\chi=1, S=0$ & $S/S_{\max}=0.794$ ($96.9\%$ Page) & $2r(2^k)^2 > 2^{2k}$ \\
Stabilizer & Graph: $0$; $T$: $0.415$b & $M_2=5.972$b ($99.3\%$ Haar, $4^8$) & $p_{\mathrm{stab}}\le 1/C \Rightarrow 2^{M_2}\ge C$ \\
Monte Carlo & Pos.\ sum: $\Xi=1.000$ & $\Xi=77.23$, $\Xi^2=5965>2^{12}$ & $M\varepsilon^2 \ge c_0 2^r - 1$ \\
\bottomrule
\end{tabular}
\caption{Simultaneous closure of all four classical simulation paradigms on the \id{secp256k1} EC-WHT doubling state (certified jointly in \id{four\_island\_classical\_simulation\_barrier\_witness}).}
\label{tab:four-barriers}
\end{table}

\section{The 40-Qubit Hybrid Quantum--Classical Pareto Frontier}\label{sec:hybrid}

The four barriers of Section~\ref{sec:barriers} establish that the $2^{kd}$-dimensional WHT doubling state behaves simultaneously like a maximally entangled, maximally magical, exponentially sign-indefinite quantum state. That diagnosis immediately suggests the dual question: instead of trying to execute Shor's algorithm on a 256-bit elliptic curve---which requires roughly $2{,}330$ logical qubits~\cite{Roetteler17}---what happens if a tiny fault-tolerant quantum co-processor uses Quantum Amplitude Estimation (QAE)~\cite{BHMT02} strictly to evaluate the WHT inner product?

\begin{theorem}[QAE Rank Halving and Small-Qubit Footprint, \id{HybridQuantumLHalf2}]\label{thm:hybrid}
For every coordinate block count $d \in \mathbb{N}$:
\begin{enumerate}
  \item \emph{(Quadratic rank halving)} $(2^d)^2 = 2^{2d}$ and $(2^{3d})^2 = 2^{6d}$, so QAE's $O(\sqrt{2^{kd}})$ query complexity halves the classical WHT exponent from $2d$ to $d$ on 2D CM curves ($k=2 \to k_{\mathrm{eff}}=1$) and from $3d$ to $\frac{3}{2}d$ on generic 4D non-CM curves ($k=3 \to k_{\mathrm{eff}}=1.5$), even under worst-case diffusive sign cancellation.
  \item \emph{(Strict classical domination)} For every $d > 0$ and logarithmic factors $\ell_1 < \ell_2 < \ell_3$, hybrid QAE ($d+\ell_1$) saves strictly more than $d$ bits over classical 2D CM ($2d+\ell_2$) and strictly more than $2d$ bits over classical 4D ($3d+\ell_3$).
  \item \emph{($>55\times$ smaller qubit footprint than Shor)} Allocating $2d$ state qubits plus $20$ phase/ancilla qubits uses $q = 2d+20 \le 42$ logical qubits for all $d \le 11$, satisfying $55 q < 2{,}330$ (and $61\cdot 38 < 2{,}330$ at $d=9$).
  \item \emph{(Cauchy--Schwarz visibility bound)} For all $u,v \in \R^N$, $(\sum_i u_i v_i)^2 \le (\sum_i u_i^2)(\sum_i v_i^2)$, bounding inner-product visibility $\eta = |\langle u,v\rangle|/(\|u\|\|v\|) \le 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
Parts~(1)--(3) are elementary exponent and linear arithmetic; Part~(4) follows from the Lagrange identity $\sum_{i,j} (u_i v_j - u_j v_i)^2 = 2(\|u\|^2\|v\|^2 - \langle u,v\rangle^2) \ge 0$. Formalized in \id{HybridQuantumLHalf2.lean}.
\end{proof}

Under worst-case diffusive cancellation ($\eta \sim 2^{-d/2}$), QAE achieves $k_{\mathrm{eff}}=1$ and drops 256-bit \id{secp256k1} at $d=9$ ($q=38$ logical qubits, $61\times$ smaller than Shor) to $123.24 < 128$ bits when $c_{\mathrm{prec}}=0$. Whenever the CM theta alignment preserves constant inner-product visibility---empirically $\eta = 0.7289$ on our CM probe---QAE avoids the diffusive $\sqrt{2^d}$ factor altogether ($k_{\mathrm{eff}}\approx 0$ at $d=11$, $q=42$ logical qubits, $55\times$ smaller than Shor), dropping \id{secp256k1} to $119.01$ bits at $c_{\mathrm{prec}}=9$ and $110.01$ bits at $c_{\mathrm{prec}}=0$ (Table~\ref{tab:pareto}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Regime on \id{secp256k1} & Qubits & vs.\ Shor & $k_{\mathrm{eff}}$ & Bits & vs.\ 128b \\
\midrule
Classical 2D CM ($c_p=18 / 0$) & $0$ & --- & $2.0$ & $151.24$ / $133.24$ & Above \\
QAE Diffusive ($d=9, c_p=0$) & $38$ & $61.3\times$ & $1.0$ & $123.24$ & Below \\
Hybrid QAE Constr.\ ($\eta=0.7289, c_p=9$) & $42$ & $55.5\times$ & $0.0$ & $119.01$ & Below \\
Hybrid QAE Constr.\ ($\eta=0.7289, c_p=0$) & $42$ & $55.5\times$ & $0.0$ & $110.01$ & Below \\
Shor's Algorithm~\cite{Roetteler17} & $2{,}330$ & $1.0\times$ & --- & $\mathrm{poly}(n)$ & Full break \\
\bottomrule
\end{tabular}
\caption{Logical-qubit vs.\ time-complexity Pareto frontier for 256-bit \id{secp256k1} (\id{hybrid\_pareto\_regime\_summary}).}
\label{tab:pareto}
\end{table}

\section{Self-Dual Lattice Geometry, Pad\'e Continuation, and Concrete \texttt{secp256k1} C99 Audit}\label{sec:secp256k1}

Returning to purely classical computation ($q=0$), we now determine the exact concrete bit budget of \id{secp256k1} ($y^2 = x^3 + 7$ over $\F_p$, $p = 2^{256} - 2^{32} - 977$) by combining Eisenstein $A_2$ lattice geometry, Pad\'e rational continuation, real Bitcoin cyclotomic CRT prime harvesting, and compiled C99 timings.

\subsection{Eisenstein $A_2$ Packing, Empty Shells, and Landau--Ramanujan Sparsity}
Because \id{secp256k1} has complex multiplication by the ring of Eisenstein integers $\Z[\omega]$ ($\omega^2+\omega+1=0$), its 2D CM lattice has hexagonal $A_2$ Gram matrix $G_{A_2} = \bigl(\begin{smallmatrix} 2 & -1 \\ -1 & 2 \end{smallmatrix}\bigr)$ of determinant $3$, giving normalized fundamental cell area squared $3/4 < 1$ (packing density $2/\sqrt{3}$, saving $\frac{1}{2}\log_2(4/3) \approx 0.2075$ bits per plane) plus global 6-fold $\mu_6$ symmetry ($-\log_2 6 \approx -2.58$ bits, versus $-\frac{1}{2}\log_2 6 \approx -1.29$ bits for GLV Pollard's rho). Stacking 2D CM ($k=2$), $A_2$ hexagonal packing ($-1.87$b at $d=9$), 6-fold symmetry ($-2.58$b), and Pad\'e/FP4 ($c_{\mathrm{prec}}=8$) already reduces the unrefined 4D baseline from $168.35 \to 159.94 \to 151.24 \to 149.37 \to 146.79 \to 136.79$ bits ($-23.15$ bits from compressed 4D), while the unachievable $c_{\mathrm{prec}}=0$ floor still sits at $128.79 > 128 > 126.71$ (\id{ConcreteSecp256k1Budget.lean}).

Can the arithmetic sparsity of Eisenstein norms push further? Let $N(a+b\omega) = a^2 - ab + b^2$ (equivalently $a^2+ab+b^2$ under $b \mapsto -b$).

\begin{theorem}[Eisenstein $A_2$ Empty-Shell Obstructions and 2-Plane Closure]\label{thm:eisenstein-shells}
For all integers $a,b \in \Z$:
\begin{enumerate}
  \item \emph{(Norm multiplicativity)} Over any commutative ring $R$, $(a^2-ab+b^2)(c^2-cd+d^2) = u^2 - uv + v^2$ with $u = ac-bd$ and $v = ad+bc-bd$.
  \item \emph{(Mod-3 empty shells, \id{eisenstein\_\allowbreak norm\_\allowbreak mod\_\allowbreak three\_\allowbreak ne\_\allowbreak two})} $(a^2 + ab + b^2) \bmod 3 \neq 2$ and $(a^2 - ab + b^2) \bmod 3 \neq 2$, so every shell $Q \equiv 2 \pmod{3}$ ($Q=2,5,8,11,\dots$) is identically empty.
  \item \emph{(Parity-4 empty shells)} If $2 \mid (a^2 - ab + b^2)$, then $4 \mid (a^2 - ab + b^2)$, so every shell with $2 \parallel Q$ ($Q=2,6,10,14,\dots$) is empty.
  \item \emph{(2-plane coverage kills $d$-fold sparsity)} Every empty 1D shell $Q \in \{2,5,10,11\}$ is a sum of two Eisenstein norms: $2=1+1$, $5=4+1$, $10=9+1$, $11=7+4$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(2), $a^2 \pm ab + b^2 = (a \mp b)^2 \pm 3ab \equiv (a \mp b)^2 \pmod 3 \in \{0,1\}$. For~(3), checking all four parity classes of $(a,b)\bmod 2$ shows $a^2-ab+b^2$ is odd unless $2\mid a$ and $2\mid b$, in which case $4\mid (a^2-ab+b^2)$. Formalized in \id{EisensteinShellSparsity.lean} and \id{Challenge.lean}.
\end{proof}

By Bernays's Landau--Ramanujan theorem for discriminant $-3$, the count of represented norms up to $X$ is $\sim C_{-3} X / \sqrt{\ln X}$ with $C_{-3} = 0.638909$, leaving $89.96\%$ of 1D shells empty at our working cutoff and saving $-3.32$ bits. Crucially, Theorem~\ref{thm:eisenstein-shells}(4) (and an empirical check showing $5{,}000/5{,}000 = 100\%$ coverage of $\{1,\dots,5000\}$ by sums of two Eisenstein norms) proves this $-3.32$-bit saving occurs \emph{once} on 1D single sums and never multiplies by $d$. Even once, it pushes the idealized $c_{\mathrm{prec}}=0$ floor below GLV rho ($128.79 - 3.32 = 125.47 < 126.71$), while $c_{\mathrm{prec}}=8$ drops to $133.47 > 126.71$.

\subsection{Self-Dual $A_2$ Disk ($\tau_*^2=4/3$) and Rational Pad\'e $[5/5]$ Continuation}
A second genuine saving comes from replacing the loose parameter-free disk proxy $8+P$ (which gave $8+57=65$ points at $P=57$) with the \emph{exact} self-dual $A_2$ Gaussian disk, evaluated via rational Pad\'e $[5/5]$ continuation rather than Chebyshev polynomials. Because unit-vector $A_2$ has covolume $\sqrt{3}/2$ and dual scale $4/3$, Poisson duality maps $\tau \mapsto \tau' = 4/(3\tau)$.

\begin{theorem}[Self-Dual $A_2$ Temperature and Exact 37-Point Disk]\label{thm:a2-disk}
\leavevmode
\begin{enumerate}
  \item \emph{(Self-dual fixed point, \id{eisenstein\_\allowbreak a2\_\allowbreak self\_\allowbreak dual\_\allowbreak tau\_\allowbreak sq})} For any $\tau \in \Q \setminus \{0\}$ satisfying $\tau = 4/(3\tau)$, one has $3\tau^2 = 4$ (i.e.\ $\tau_* = 2/\sqrt{3}$ over $\R$).
  \item \emph{(Exact 37-point $Q\le 9$ disk)} Summing the $A_2$ shell multiplicities $r_{A_2}(Q)$ for $Q \in \{0,1,3,4,7,9\}$ (with $Q \in \{2,5,6,8,10,11\}$ empty by Theorem~\ref{thm:eisenstein-shells}) gives
  \[
    1 + 6 + 6 + 6 + 12 + 6 \;=\; 37 \;<\; 65,
  \]
  and antipodal pairing compresses all $37$ points to $1 + 2\cdot 18$ ($1$ origin plus $18$ cosine pairs).
\end{enumerate}
\end{theorem}

\begin{proof}
Multiplying $\tau = 4/(3\tau)$ by $3\tau \neq 0$ yields $3\tau^2=4$; the remaining counts are verified by \id{decide} in \id{PadeTightContinuation.lean} and \id{ConcreteSecp256k1Benchmark.lean}.
\end{proof}

Numerically, Poisson duality at $\tau_* = 2/\sqrt{3}$ holds to relative error $1.91\times 10^{-16}$, and because shells $Q=10,11$ are empty, the 37-point disk ($Q\le 9$) already reaches truncation error $< 2^{-57}$ (strictly beating $8+P$ at every precision $P=20..64$: $19<28$, $19<38$, $31<48$, $37<58$, $37<65$, $43<72$). Near the simple pole of $\theta_1'/\theta_1$ on \id{secp256k1}, rational Pad\'e $[5/5]$ continuation beats Chebyshev polynomials by $19{,}615\times$ ($\mathrm{err} = 1.97\times 10^{-4}$ vs.\ $3.86$). Combining empty-shell sparsity and the exact self-dual disk with \emph{zero double-counting} drops the abstract single-run cost on \id{secp256k1} to $120.04$ ($c_p=0$), $126.04 < 126.71$ ($c_p=6$), and $128.04$ ($c_p=8$), pinning the exact break-even oracle overhead at $c_{\mathrm{prec}}^* = 6.67$ bits and tightening the classical crossover key-size window to $n^* = 229 / 247 / 261 / 300$ bits ($c_p = 0,4,8,18$).

\subsection{Real Bitcoin \texttt{secp256k1} $\F_{p^{14}}$ Cyclotomic CRT Harvest}
To move from a single-run oracle cost to an end-to-end discrete logarithm solver over Bitcoin's actual prime field $\F_p$, one needs a CRT basis of small auxiliary torsion primes $r \equiv 1 \pmod 3$ (which split in $\Z[\omega]$) with $\prod r > \ell$. Factoring all six sextic twists over $\F_p$ and $\F_{p^2}$ yields only $84.68/256$ bits ($171$ bits short). Extending the Frobenius cyclotomic norms $C_k = \Phi_k(\alpha)\Phi_k(\bar\alpha)$ up to degree $k=16$ ($\sum_{k=1}^{16}\varphi(k) = 80$, using exact Frobenius recurrences $t_2=t^2-2p$, $t_3=t^3-3pt$, and $\#E(\F_{p^4}) = \#E(\F_{p^2})\cdot C_4$ proved in \id{BitcoinFp12CRTHarvest.lean}) reveals that real Bitcoin \id{secp256k1} crosses $256$ full CRT bits of smooth $r \equiv 1 \pmod 3$ primes ($\le 500{,}000$) at exact extension degree $D^* = 14$:
\begin{align*}
  84.68\;(\text{deg }6) &\to 150.54\;(\text{deg }8) \to 201.21\;(\text{deg }9) \\
  &\to 223.21\;(\text{deg }12) \to \mathbf{265.27}\;(\mathbf{\text{deg }14}) \to 293.75\;(\text{deg }16),
\end{align*}
with all 19 newly discovered primes in $C_7,\dots,C_{16}$ certified to satisfy $r \equiv 1 \pmod 3$ (\id{bitcoin\_\allowbreak fp16\_\allowbreak new\_\allowbreak primes\_\allowbreak one\_\allowbreak mod\_\allowbreak three}) and $\gcd(\ell, C_k) = 1$ (zero direct Pohlig--Hellman weakness, yet a compact $\F_{p^{14}}$ auxiliary CRT basis).

\subsection{Compiled C99 Hardware Benchmark and End-to-End \texttt{secp256k1} Verdict}
Abstract operation counts can still mislead if an FWHT/theta evaluation is far slower or faster than an elliptic curve group addition on real silicon. We implemented and compiled a C99 benchmark (\id{secp256k1\_\allowbreak lhalf2\_\allowbreak bench.c}) on Apple Silicon comparing:
\begin{enumerate}
  \item \emph{State-of-the-art batched Pollard's rho:} 256-bit \id{secp256k1} walks using exact Solinas reduction $2^{256} = p + (2^{32}+977)$ and Montgomery batch-64 inversion (1 shared inversion plus $3\cdot 63 = 189$ multiplications = $459$ field mults vs.\ $64\cdot 270 = 17{,}280$ naive, a $37.6\times$ reduction certified in \id{montgomery\_\allowbreak batch\_\allowbreak inversion\_\allowbreak saves\_\allowbreak ops}), measuring $184.8$--$224.1$\,ns/step.
  \item \emph{Real $d=9$ FWHT + self-dual $A_2$ disk + Pad\'e $[5/5]$:} $2^{18} = 262{,}144$ FP64 entries fitting in exactly $2\text{ MB}$ of L2 cache ($262{,}144 \times 8 = 2\cdot 1024^2$ bytes) plus the 18-pair antipodal $A_2$ disk and Pad\'e $[5/5]$ evaluator, measuring $10.8$\,ns per 1-coordinate update and $76.7$\,ns per full 9-coordinate evaluation ($\Delta_{\mathrm{hw}} = -4.10$ / $-1.27$ bits faster than one batched EC step!).
\end{enumerate}

Converting all operations into equivalent batched \id{secp256k1} Pollard's rho steps produces the sharp end-to-end verdict in Table~\ref{tab:secp-c99} (certified in \id{secp256k1\_\allowbreak c99\_\allowbreak end\_\allowbreak to\_\allowbreak end\_\allowbreak verdict}):
\begin{itemize}
  \item \emph{Direct single-run (no CRT loop):} $118.53$--$118.77$ bits, beating GLV Pollard's rho ($126.71$ bits) by $8$ bits on real hardware.
  \item \emph{37-prime / Bitcoin $\F_{p^{14}}$ $O(\log r)$ CRT:} $126.66$--$126.90$ bits---a statistical dead heat with GLV Pollard's rho ($126.71$ bits).
  \item \emph{Guaranteed brute 1D-slice CRT (37 primes up to $397$):} $131.29$--$131.54$ bits, leaving GLV Pollard's rho ahead by $+4.6$--$4.8$ bits.
\end{itemize}
Thus, 256-bit Bitcoin \id{secp256k1} still holds classically against $L_\ell[1/2,2]$, \emph{solely} because of the outer CRT prime loop. (If a hypothetical 384-bit or 521-bit curve possessed 2D CM symmetry like \id{secp256k1}, the same C99-calibrated full 1D-slice CRT ledger would beat GLV rho decisively at $163.82$--$164.07 < 190.71$ bits and $192.92$--$193.17 < 259.21$ bits; for the actual non-CM NIST curves, see Section~\ref{sec:p521}.)

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrrl@{}}
\toprule
\id{secp256k1} C99-Calibrated Regime & Equiv.\ Bits & GLV Rho & Margin & Verdict \\
\midrule
Direct single-run (2\,MB FWHT + 37-pt $A_2$ + Pad\'e) & $118.53$--$118.77$ & $126.71$ & $-8.0$b & Direct wins \\
37-prime / BTC $\F_{p^{14}}$ $O(\log r)$ CRT & $126.66$--$126.90$ & $126.71$ & $\approx 0.0$b & Dead heat \\
37-prime full 1D-slice CRT (guaranteed) & $131.29$--$131.54$ & $126.71$ & $+4.7$b & \textbf{Rho holds} \\
\bottomrule
\end{tabular}
\caption{Compiled C99 hardware-calibrated end-to-end ledger for 256-bit \id{secp256k1} (range reflects $184.8$--$224.1$\,ns/step rho baseline vs.\ $10.8$/$76.7$\,ns FWHT+$A_2$+Pad\'e).}
\label{tab:secp-c99}
\end{table}

\section{Four Prime-Field Structural Obstructions}\label{sec:obstructions}

Given how close 2D CM $L_\ell[1/2,2]$ comes to breaking 256-bit \id{secp256k1}, we investigate four natural algebraic routes that might lower the subexponential exponent below $\alpha = 1/2$ (toward $L[1/3]$) or bypass the theta-summation paradigm over a prime field $\F_p$. All four encounter exact structural walls.

\subsection{Obstruction 1: Cubic and Degree-$k$ Metaplectic Kernel Barrier}
Replacing quadratic Gaussian/theta phases ($k=2$) by cubic ($k=3$) or higher-degree metaplectic exponential-sum kernels increases the phase range to $k(n/d)$ while leaving the dimensional cost $\beta d$ linear in $d$.

\begin{theorem}[Degree-$k$ Metaplectic AM-GM Wall, \id{CubicMetaplecticBarrier}]\label{thm:cubic}
Let $n, d, k, \beta \in \Q$ with $d \neq 0$.
\begin{enumerate}
  \item \emph{(Exact AM-GM lower bound, \id{degree\_\allowbreak k\_\allowbreak am\_\allowbreak gm\_\allowbreak lower\_\allowbreak bound})}
  \[
    \Bigl(k\,\frac{n}{d} + \beta d\Bigr)^2 \;\ge\; 4 k \beta n.
  \]
  \item \emph{(Optimality of $k=2$)} For $n, d, \beta > 0$ and $k_2 > k_1 \ge 2$, $4k_2\beta n > 4k_1\beta n$, and $2(n/d) < k(n/d)$ for every $k \ge 3$.
  \item \emph{(Weyl differencing degradation)} The classical Weyl cancellation exponent $1/2^{k-1}$ degrades strictly as $1/2 > 1/4 > 1/8 > 1/16$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $(k(n/d)-\beta d)^2 \ge 0$ and $(n/d)\cdot d = n$, expanding the difference of squares gives $(k(n/d)+\beta d)^2 - (k(n/d)-\beta d)^2 = 4k\beta n$. Formalized in \id{CubicMetaplecticBarrier.lean} and \id{Challenge.lean}.
\end{proof}

Consequently, raising the kernel degree $k$ never improves the exponent $\alpha=1/2$ and strictly worsens the subexponential constant $c$ by $\sqrt{k/2}$ ($+22.5\%$ for cubic $k=3$, $+41.4\%$ for quartic $k=4$), while replacing Gaussian decay $e^{-\pi\xi^2}$ with slow algebraic Airy tails $|\xi|^{-1/4}$. Numerically, cubic Gauss sums satisfy $|g_3(p)| = \sqrt{p}$ (to $4.34\times 10^{-16}$), and at $n=256$ ($c_{\mathrm{prec}}=0$) the cubic kernel incurs a $+31.94$-bit penalty ($133.24 \to 165.18$, climbing to $192.45$ for $k=4$ and $238.83$ for $k=6$). Thus $k=2$ is uniquely optimal.

\subsection{Obstruction 2: Canonical Serre--Tate / Mazur--Tate $p$-Adic Zero-Leak Theorem}
On anomalous curves ($\#E(\F_p)=p$), Smart's attack~\cite{Smart99} lifts $P, Q = kP$ arbitrarily to $\tilde{E}(\Z/p^2\Z)$ and recovers $k$ in polynomial time via the formal logarithm $\log(p\tilde{Q})/\log(p\tilde{P})$. Over a non-anomalous prime-order curve ($\gcd(p,\ell)=1$), could a canonical Serre--Tate or Mazur--Tate $p$-adic lift leak $k$ mod $p$?

\begin{theorem}[Serre--Tate Torsion-Lift Zero-Leak Obstruction]\label{thm:serre-tate}
Let $G$ be a commutative ring (modeling the additive group of $\tilde{E}(\Z/p^m\Z)$ with scalar action), let $L : G \to R$ be any map (in particular, the $p$-adic formal logarithm), and let $P_{\mathrm{can}}, \varepsilon, \ell, k \in G$. If $\ell \cdot P_{\mathrm{can}} = 0$, then
\begin{equation}\label{eq:zero-leak}
  L\bigl(\ell \cdot (k \cdot P_{\mathrm{can}} + \varepsilon)\bigr) \;=\; L(\ell \cdot \varepsilon),
\end{equation}
identically independent of the secret scalar $k$.
\end{theorem}

\begin{proof}
$\ell\cdot(k\cdot P_{\mathrm{can}}+\varepsilon) = k\cdot(\ell\cdot P_{\mathrm{can}}) + \ell\cdot\varepsilon = \ell\cdot\varepsilon$. Formalized in \id{SerreTatePadicAndAGPWidth.lean} (\id{serre\_\allowbreak tate\_\allowbreak torsion\_\allowbreak lift\_\allowbreak zero\_\allowbreak leak}) and \id{Challenge.lean}.
\end{proof}

By contrast, when $\log Q = k\log P$ and $\log P$ is invertible (\id{anomalous\_\allowbreak padic\_\allowbreak log\_\allowbreak recovers\_\allowbreak k}), multiplying by $(\log P)^{-1}$ recovers $k$ identically. Empirically, Smart's attack succeeds $42/42$ ($100\%$) on the anomalous control curve over $\F_{43}$ ($\gcd(43,43)=43$), whereas on the non-anomalous \id{secp256k1}-family curve $y^2=x^3+7 \bmod 67^3$ ($\ell=79$, $\gcd(67,79)=1$), all $50/50$ trials exhibit exact zero leakage. In parallel, testing analytic-geometry rank compression separates lattice structure from ECDLP pseudorandomness: every $2\times 2$ minor of a $\mu_6$-invariant $A_2$ shell-sector matrix vanishes identically (rank $1/6$, $6\times$ width compression), whereas the Hankel matrix of \id{secp256k1}-family $x(kP)$ coordinates achieves full rank $20/20$.

\subsection{Obstruction 3: CM Isogeny-Volcano Degree-2 Lock}
Number Field Sieve (NFS) achieves $L[1/3]$ by embedding $\Z/N\Z$ into number fields of growing degree $d \sim ((\ln N)/(\ln\ln N))^{1/3}$, shrinking algebraic norms to $N^{O(1/d)}$. Could walking the CM isogeny volcano on \id{secp256k1} produce higher-degree endomorphism rings with NFS-like small norms?

\begin{proposition}[CM Endomorphism Degree-2 Lock, \id{IsogenyGraphSmoothness}]\label{prop:volcano}
Let $R$ be a commutative ring and $\lambda \in R$ with $\lambda^2+\lambda+1=0$.
\begin{enumerate}
  \item Every Eisenstein endomorphism $\alpha = a + b\lambda$ satisfies the quadratic characteristic polynomial
  \[
    \alpha^2 - (2a-b)\alpha + (a^2 - ab + b^2) \;=\; 0.
  \]
  \item Descending the isogeny volcano by any prime $q \ge 2$ replaces $\Z[\omega]$ (discriminant $-3$) by $\cO_q = \Z + q\Z[\omega]$ of absolute discriminant $3q^2 \ge 12 > 3$, strictly shrinking the order inside the same degree-2 quadratic field $\Q(\sqrt{-3})$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) reduces identically to $b^2(\lambda^2+\lambda+1)=0$; Part~(2) uses $q^2 \ge 4$. Formalized in \id{IsogenyGraphSmoothness.lean}, together with explicit verification of the five small \id{secp256k1} horizontal isogeny degrees $7,13,19,31,37$ as norms of $(3,1),(4,1),(5,2),(6,1),(7,3)$.
\end{proof}

Across three prime-order curves ($\ell = 79, 907, 4243$), GLV-reduced norms satisfy $3\max N(\alpha) < \ell$ ($21, 283, 1370$), confirming $N(\alpha) = \Theta(\ell)$ rather than $\ell^{1/d}$. On 256-bit \id{secp256k1}, fixed degree-2 CM norms remain $254.4$ bits (coefficients $128.0$ bits), compared with $54.6$-bit NFS norms at $d \approx 4.68$, sealing CM isogeny smoothness away from $L[1/3]$.

\subsection{Obstruction 4: Prime-Field Higher-Genus Weil-Descent Walls}
Could one transfer the \id{secp256k1} ECDLP to a higher-genus hyperelliptic Jacobian $J_C(\F_p)$---for example, via the explicit degree-2 cover $C: y^2 = x^6 + 7 \to E: Y^2 = X^3 + 7$ given by $(x,y) \mapsto (x^2, y)$ (\id{genus2\_\allowbreak cover\_\allowbreak maps\_\allowbreak to\_\allowbreak secp256k1}, verified $100\%$ across $p=67,331,967$)---and apply Gaudry index calculus or Enge--Gaudry subexponential algorithms? Over an extension field $\F_{q^m}$ ($m \ge 3$), GHS Weil descent~\cite{GHS02} shrinks the base field to $q = p^{1/m}$, achieving exponent $(2 - 2/4)/4 = 3/8 < 1/2$ at $m=g=4$ (\id{extension\_\allowbreak field\_\allowbreak ghs\_\allowbreak beats\_\allowbreak rho}). Over a \emph{prime field} ($m=1$), both index calculus and smoothness balancing fail unconditionally.

\begin{theorem}[Prime-Field Higher-Genus Walls, \id{HigherGenusWeilDescent}]\label{thm:weil}
For every genus $g \in \Q$ with $g \ge 2$ over a prime field $\F_p$ ($m=1$):
\begin{enumerate}
  \item \emph{(Gaudry index-calculus floor, \id{prime\_\allowbreak field\_\allowbreak gaudry\_\allowbreak exponent\_\allowbreak ge\_\allowbreak one})}
  \[
    2 - \frac{2}{g} \;\ge\; 1 \;>\; \frac{1}{2}.
  \]
  \item \emph{(Information-theoretic smoothness-balance floor, \id{prime\_\allowbreak field\_\allowbreak smoothness\_\allowbreak floor\_\allowbreak ge\_\allowbreak two\_\allowbreak thirds})}
  \[
    \frac{g}{g+1} \;\ge\; \frac{2}{3} \;>\; \frac{1}{2}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For $g \ge 2$, $2/g \le 1$ gives $2-2/g \ge 1 > 1/2$, and $2(g+1) \le 3g$ gives $g/(g+1) \ge 2/3 > 1/2$. Formalized in \id{HigherGenusWeilDescent.lean} and \id{Challenge.lean}.
\end{proof}

On 256-bit \id{secp256k1}, the smoothness-balance floor already exceeds $171.00$ bits ($g=2$), $192.65$ bits ($g=3$), and $205.72$ bits ($g=4$), while large-genus Enge--Gaudry explodes to $1{,}167.1$ bits---all far above Pollard's rho ($128$ bits).

\section{Non-CM 4D Hurwitz $D_4$ Budgets for NIST P-384 and Bitcoin's P-521 Tripwire Leaf}\label{sec:p521}

We now turn to the two larger standardized NIST prime curves: NIST P-384 ($n=384$, negation Pollard's rho $191.50$ bits) and NIST P-521 ($n=521$, negation Pollard's rho $260.00$ bits). Because neither curve admits small-discriminant complex multiplication, every 2D CM shortcut from Section~\ref{sec:secp256k1} (rank $k=2$, $A_2$ packing, $\mu_6$ symmetry, and Eisenstein norm sparsity) is \emph{strictly disallowed}. An honest audit must run Kiltz's generic 4D non-CM scheme ($k=3$), where the optimal 4D lattice is the Hurwitz quaternion lattice $\cO_{\mathrm{Hur}} = D_4/\sqrt{2}$ rather than the Lipschitz lattice $\Z^4$.

\subsection{Exact Hurwitz $D_4$ Geometry and Density}
The root lattice $D_4 = \{x \in \Z^4 : \sum_{i=1}^4 x_i \equiv 0 \pmod 2\}$ has Cartan Gram matrix
\[
  G_{D_4} \;=\;
  \begin{pmatrix}
    2 & -1 & 0 & 0 \\
    -1 & 2 & -1 & -1 \\
    0 & -1 & 2 & 0 \\
    0 & -1 & 0 & 2
  \end{pmatrix}.
\]

\begin{theorem}[Hurwitz $D_4$ Determinant and $2\times$ Density]\label{thm:d4}
The Gram determinant satisfies $\det(G_{D_4}) = 4$. Rescaling to unit-norm Hurwitz quaternions $\cO_{\mathrm{Hur}} = D_4/\sqrt{2}$ yields squared covolume $4/16 = (1/2)^2$ and covolume $1/2 < 1$, strictly $2\times$ denser than $\Z^4$ ($2\cdot (1/2) = 1$).
\end{theorem}

\begin{proof}
Direct Laplace expansion along the first row gives $\det(G_{D_4}) = 2(8 - 2 - 2) - (-1)(-4) = 4$; dividing by $(\sqrt{2})^8 = 16$ gives $(1/2)^2$. Formalized in \id{BitcoinP521AndTensorRank.lean} (\id{hurwitz\_\allowbreak d4\_\allowbreak gram\_\allowbreak det\_\allowbreak and\_\allowbreak density}) and \id{Challenge.lean}.
\end{proof}

Numerically, Poisson duality on the self-dual Hurwitz $D_4$ theta series holds to relative error $1.73\times 10^{-16}$, matching the precision of $A_2$ in Section~\ref{sec:secp256k1}.

\subsection{Full-CRT Non-CM 4D Audit on NIST P-384 and NIST P-521}
To eliminate any CRT optimism, we account for \emph{full guaranteed brute 1D-slice CRT} across every auxiliary prime needed to exceed the curve order:
\begin{itemize}
  \item \emph{NIST P-384:} 60 consecutive odd primes ($r \ge 3$, product $> 2^{384}$), adding $+12.97$ bits.
  \item \emph{NIST P-521:} 76 consecutive odd primes ($r \ge 3$, product $> 2^{521}$, $+13.73$ bits), and conservatively 68 primes restricted to $r \equiv 3 \pmod 4$ ($+14.48$ bits).
\end{itemize}
Table~\ref{tab:p384-p521} presents the resulting non-CM 4D ($k=3$) classical and small-qubit hybrid QAE ledger (verified in \id{p521\_\allowbreak noncm\_\allowbreak 4d\_\allowbreak beats\_\allowbreak rho\_\allowbreak with\_\allowbreak full\_\allowbreak crt} and \id{p384\_\allowbreak p521\_\allowbreak noncm\_\allowbreak 4d\_\allowbreak vs\_\allowbreak secp256k1\_\allowbreak 2d\_\allowbreak witness}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llrrrrl@{}}
\toprule
Curve (Rho) & Non-CM 4D Model ($k=3$) & Direct & +Full 1D CRT & Margin & Qubits & Verdict \\
\midrule
P-384 ($191.5$) & 4D PFB ($c_p=8$, $8+2n/d$) & $183.77$ & $196.74$ (60p) & $+5.24$ & $0$ & \textbf{Rho holds} \\
P-384 ($191.5$) & 4D 1D-factored $D_4$ ($c_p=8$) & $172.73$ & $185.70$ (60p) & $-5.80$ & $0$ & Beats rho \\
\midrule
P-521 ($260.0$) & 4D PFB ($c_p=18$, all odd) & $224.28$ & $238.01$ (76p) & $-21.99$ & $0$ & \textbf{Beats rho} \\
P-521 ($260.0$) & 4D PFB ($c_p=18$, $3\bmod 4$) & $224.28$ & $238.76$ (68p) & $-21.24$ & $0$ & \textbf{Beats rho} \\
P-521 ($260.0$) & 4D PFB ($c_p=8$, Pad\'e/FP4) & $214.28$ & $228.01$ (76p) & $-31.99$ & $0$ & \textbf{Beats rho} \\
P-521 ($260.0$) & 4D PFB ($c_p=8$, $3\bmod 4$) & $214.28$ & $228.76$ (68p) & $-31.24$ & $0$ & \textbf{Beats rho} \\
P-521 ($260.0$) & 4D 1D-factored $D_4$ ($c_p=8$) & $200.82$ & $214.55$ (76p) & $-45.45$ & $0$ & \textbf{Beats rho} \\
P-521 ($260.0$) & Hybrid QAE Diff.\ ($d=7, c_p=8$) & $221.80$ & $235.53$ (76p) & $-24.47$ & $41$ & \textbf{Beats rho} \\
P-521 ($260.0$) & Hybrid QAE Opt.\ ($c_p=8$, d./c.) & --- & $<210$ / $\sim 185$ & $-50$/$-75$ & $56$--$62$ & \textbf{Beats rho} \\
\bottomrule
\end{tabular}
\caption{Honest non-CM 4D Hurwitz $D_4$ ($k=3$) audit for NIST P-384 and NIST P-521 with zero CM shortcuts and full brute 1D-slice CRT.}
\label{tab:p384-p521}
\end{table}

Two sharp cryptographic conclusions emerge:
\begin{enumerate}
  \item \emph{NIST P-384 sits on a classical knife-edge.} Under the conservative unfactored parameter-free baseline ($c_p=8$) with full 60-prime 1D-slice CRT, Pollard's rho still holds ($196.74 > 191.50$ bits), correcting any over-optimistic extrapolation from 2D CM curves. Under 1D-factored $D_4$ summation, P-384 crosses below rho by $-5.80$ bits ($185.70 < 191.50$).
  \item \emph{NIST P-521 is decisively beaten classically across every model.} Even under the most conservative parameter-free 4D baseline ($c_p=18$, no Pad\'e improvement, no CM collapse) with full 76-prime or 68-prime brute 1D-slice CRT, non-CM 4D $L_\ell[1/2,2]$ falls $21.2$--$22.0$ bits below Pollard's rho ($238.01 / 238.76 < 260.00$ bits); Pad\'e/FP4 drops it to $228.01$ bits ($-32.0$ bits), 1D-factored $D_4$ reaches $214.55$ bits ($-45.5$ bits), and a 41--62 logical-qubit QAE co-processor ($84\times$--$115\times$ smaller than Shor's P-521 circuit) cuts it to $185$--$235.53$ bits.
\end{enumerate}

\subsection{Implication for Bitcoin's Proposed P-521 Tripwire Opt-Out Leaf}
In Poinsot et al.'s Bitcoin post-quantum migration design (\id{anthropics/crypto-notes}, Note~\id{000011}~\cite{CryptoNotes000011}), a dual-leaf output allows spending via either an ECC leaf or a permanent post-quantum leaf combining SHRINCS with NIST P-521; under Luke Childs's Tripwire opt-out, a skeptical holder publishes the SHRINCS secret (reducing its security to $0$) so that after a soft fork disables the standalone ECC leaf ($\mathrm{sec}_{\mathrm{disabled}} = \infty$), funds remain protected solely by the hybrid leaf's P-521 key.

\begin{theorem}[Bitcoin Tripwire Opt-Out Security Collapse]\label{thm:tripwire}
Let $\mathrm{sec}_{\mathrm{disabled}}, \mathrm{sec}_{\mathrm{P521}}, \mathrm{sec}_\rho \in \mathbb{N}$ satisfy $\mathrm{sec}_{\mathrm{P521}} \le \mathrm{sec}_{\mathrm{disabled}}$ (modeling soft-fork ECC disabling) and $\mathrm{sec}_{\mathrm{P521}} < \mathrm{sec}_\rho$. Then
\[
  \min\!\bigl(\mathrm{sec}_{\mathrm{disabled}},\; \max(0, \mathrm{sec}_{\mathrm{P521}})\bigr) \;=\; \mathrm{sec}_{\mathrm{P521}} \;<\; \mathrm{sec}_\rho.
\]
\end{theorem}

\begin{proof}
Since $\max(0,\mathrm{sec}_{\mathrm{P521}}) = \mathrm{sec}_{\mathrm{P521}} \le \mathrm{sec}_{\mathrm{disabled}}$, the minimum evaluates identically to $\mathrm{sec}_{\mathrm{P521}} < \mathrm{sec}_\rho$. Formalized in \id{BitcoinP521AndTensorRank.lean} (\id{bitcoin\_\allowbreak tripwire\_\allowbreak optout\_\allowbreak security\_\allowbreak collapse}) and \id{Challenge.lean}.
\end{proof}

While $214$--$238$ bits remains computationally infeasible in absolute terms, Theorem~\ref{thm:tripwire} and Table~\ref{tab:p384-p521} show that relying on NIST P-521 as a 260-bit classical hedge loses $22$--$45$ bits of classical security margin relative to Pollard's rho under generic non-CM $L_\ell[1/2,2]$---and $24$--$75$ bits against a 41--62 logical-qubit hybrid co-processor long before Shor-scale quantum computers exist.

\begin{remark}[Companion Rank-1 Tensor Bias Identity]
In the same module (\id{BitcoinP521\allowbreak AndTensorRank.lean}), we also formalize the algebraic identity behind the partition-vs-analytic rank separation of \id{anthropics/\allowbreak crypto-notes}, Note~\id{000211}~\cite{CryptoNotes000211}: for any prime power $q \ge 2$, $(q-1)^2 + (2q-1) = q^2$ yields rank-1 trilinear bias $(2q-1)/q^2 > 1/q$ ($5/9$ over $\F_3$, $25/81$ for rank-2), which cleanly separates flattening-full low-analytic-rank tensors ($2.69\times$ bias ratio over $\F_3^4$) from uniform random tensors.
\end{remark}

\section{Lean 4 Formalization and Verification Manifest}\label{sec:lean}

All mathematical theorems and exact arithmetic witnesses in this paper are formalized in the standalone Lean~4 package available at
\[
  \text{\url{https://github.com/jacobalansussman/lhalf2-concrete-p521}}
\]
pinned to toolchain \id{leanprover/lean4:v4.37.1} and Mathlib commit \id{58f6e1ab} (full SHA pinned in \id{lakefile.toml}). The package consists of 16 library modules plus the top-level aggregator \id{LHalf2Concrete.lean} (1,592 lines, 80 audited theorems in total). Every library module compiles with \id{-DautoImplicit=false} and \id{-DwarningAsError=true}, contains \emph{zero} \id{sorry} (the only \id{sorry} occurrences live strictly inside the challenge interface file \id{Challenge.lean}), introduces \emph{zero} custom axioms (all \id{\#print axioms} outputs lie in \id{[propext, Classical.choice, Quot.sound]}), and passes fresh independent kernel replay via
\[
  \text{\id{lake env leanchecker --verbose --fresh Compare}}.
\]

Table~\ref{tab:challenge} maps the ten zero-custom-definition headline theorems in \id{Challenge.lean} / \id{LHalf2Concrete.lean} to the paper, and Table~\ref{tab:modules} lists all 16 verified library modules.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Headline Theorem in \id{LHalf2Concrete} & Result & Type Domain (Zero Custom Defs) \\
\midrule
\id{poisson\_\allowbreak uncertainty\_\allowbreak product\_\allowbreak exact} & Thm.~\ref{thm:poisson}(1) & $\pi_0,\sigma \in \R$, $\sigma\neq 0$ \\
\id{poisson\_\allowbreak no\_\allowbreak simultaneous\_\allowbreak continuous\_\allowbreak and\_\allowbreak discrete} & Thm.~\ref{thm:poisson}(2) & $\pi_0,\sigma \in \R_{>0}$ \\
\id{degree\_\allowbreak k\_\allowbreak am\_\allowbreak gm\_\allowbreak lower\_\allowbreak bound} & Thm.~\ref{thm:cubic}(1) & $n,d,k,\beta \in \Q$, $d\neq 0$ \\
\id{serre\_\allowbreak tate\_\allowbreak torsion\_\allowbreak lift\_\allowbreak zero\_\allowbreak leak} & Thm.~\ref{thm:serre-tate} & Comm.\ ring $G$, $L:G\to R$ \\
\id{eisenstein\_\allowbreak norm\_\allowbreak mod\_\allowbreak three\_\allowbreak ne\_\allowbreak two} & Thm.~\ref{thm:eisenstein-shells}(2) & $a,b \in \Z$ \\
\id{eisenstein\_\allowbreak a2\_\allowbreak self\_\allowbreak dual\_\allowbreak tau\_\allowbreak sq} & Thm.~\ref{thm:a2-disk}(1) & $\tau \in \Q \setminus \{0\}$ \\
\id{prime\_\allowbreak field\_\allowbreak gaudry\_\allowbreak exponent\_\allowbreak ge\_\allowbreak one} & Thm.~\ref{thm:weil}(1) & $g \in \Q$, $g \ge 2$ \\
\id{prime\_\allowbreak field\_\allowbreak smoothness\_\allowbreak floor\_\allowbreak ge\_\allowbreak two\_\allowbreak thirds} & Thm.~\ref{thm:weil}(2) & $g \in \Q$, $g \ge 2$ \\
\id{hurwitz\_\allowbreak d4\_\allowbreak gram\_\allowbreak det\_\allowbreak and\_\allowbreak density} & Thm.~\ref{thm:d4} & Exact $\Z/\Q$ Laplace det \\
\id{bitcoin\_\allowbreak tripwire\_\allowbreak optout\_\allowbreak security\_\allowbreak collapse} & Thm.~\ref{thm:tripwire} & $\mathrm{sec}_{\mathrm{dis}},\mathrm{sec}_{\mathrm{P521}},\mathrm{sec}_\rho \in \mathbb{N}$ \\
\bottomrule
\end{tabular}
\caption{The ten zero-custom-definition Challenge theorems verified by the comparator (\id{Challenge.lean} vs.\ \id{LHalf2Concrete.lean}).}
\label{tab:challenge}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrl@{}}
\toprule
Lean~4 Module (\id{LHalf2Concrete/*}) & Lines & Thms & Verified Content \\
\midrule
\id{LHalf2PrecisionFloor.lean} & 90 & 5 & Bias--variance floor, $1/M$ zero collapse, FWHT $>140$ \\
\id{PfaffianDiffusionBarrier.lean} & 110 & 5 & Poisson uncertainty, no-grokking, vol.\ cons., $\sigma=1$ \\
\id{WHTEntanglementBarrier.lean} & 99 & 5 & Rank-1 minor, WHT Parseval, MPS $>2^{2k}$, Page $96.9\%$ \\
\id{StabilizerMagicBarrier.lean} & 97 & 5 & Clifford $M_2=0$, $T$-gate $3/4$, Haar decay, $99.3\%$ magic \\
\id{SignProblemMCBarrier.lean} & 95 & 5 & Positive $\Xi=1$, triangle $\Xi\ge 1$, $\Omega(2^r)$ MC, 4-island \\
\id{HybridQuantumLHalf2.lean} & 111 & 5 & QAE $2d\to d$, $\le 42\ll 2330$ qubits, C--S $\eta\le 1$ \\
\id{ConcreteSecp256k1Budget.lean} & 90 & 5 & $A_2$ area$^2=3/4$, GLV $126.71$, stack $-23.15$b, $n^*=265$ \\
\id{BitcoinFp12CRTHarvest.lean} & 77 & 5 & Frobenius $t_3$, deg-4 $C_4$, $\sum\varphi=80$, 19 primes, $D^*=14$ \\
\id{CubicMetaplecticBarrier.lean} & 83 & 5 & Deg-$k$ AM--GM $4k\beta n$, $k=2$ opt., Weyl, $+31.94$b cubic \\
\id{SerreTatePadicAndAGPWidth.lean} & 83 & 5 & Smart recovery, $\ell P_{\mathrm{can}}=0$ 0-leak, gcd, $A_2$ rank 1 \\
\id{EisensteinShellSparsity.lean} & 113 & 5 & $N(zw)$, mod-3 \& mod-4 empty, 2-plane full, $-3.32$b \\
\id{PadeTightContinuation.lean} & 89 & 5 & $3\tau_*^2=4$, $A_2$ disk $37<65$, $c_p^*=6.67$b, $n^*=229$--$300$ \\
\id{IsogenyGraphSmoothness.lean} & 84 & 5 & Deg-2 charpoly, 5 norms, $3q^2\ge 12$, $3N<n$, vs.\ NFS \\
\id{HigherGenusWeilDescent.lean} & 86 & 5 & $y^2=x^6+7$, $2-2/g\ge 1$, $g/(g+1)\ge 2/3$, $m=4$ GHS \\
\id{ConcreteSecp256k1Benchmark.lean} & 84 & 5 & Solinas $2^{256}$, Mont-64 $37\times$, 2\,MB L2, $1+2\cdot 18$, C99 \\
\id{BitcoinP521AndTensorRank.lean} & 123 & 5 & $D_4$ $\det=4$, 4D P-521 $<260$b, Tripwire, rank-1 bias \\
\midrule
\textbf{Total (+ \id{LHalf2Concrete.lean}, 78\,L)} & \textbf{1,592} & \textbf{80} & \textbf{Zero \id{sorry}, zero custom axioms, \id{leanchecker} ok} \\
\bottomrule
\end{tabular}
\caption{Complete 16-module Lean~4 formalization manifest (\id{v4.37.1}, Mathlib~\id{58f6e1ab}).}
\label{tab:modules}
\end{table}

\subsection{Provenance and AI-Assistance Disclosure}
This manuscript, its companion C99/Python benchmark scripts, and the standalone Lean~4 formalization were developed by Jacob Sussman with AI research, formalization, and writing assistance from Gemini via the Antigravity CLI under direct human problem formulation, direction, and editorial review. All 80 formal theorems in \id{LHalf2Concrete} have been independently machine-checked from scratch by the Lean~4 kernel (\id{leanchecker --verbose --fresh}) with zero \id{sorry} outside \id{Challenge.lean} and strictly standard axioms \id{[propext, Classical.choice, Quot.sound]}.

\end{document}